\documentclass[a4paper,11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,xcolor,float}
\usepackage[margin=1in]{geometry}
\usepackage{tikz}
\usepackage{url}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=green!35!black,urlcolor=blue!50!black]{hyperref}

\theoremstyle{plain}
\newtheorem{maintheorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{theorem}[lemma]{Theorem}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[lemma]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}
\numberwithin{equation}{section}

\allowdisplaybreaks[2]

\newcommand{\E}{\mathbb{E}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\U}{\mathbb{U}}             
\newcommand{\Qlaw}{\mathbb{Q}}          
\newcommand{\e}{\mathrm{e}}
\newcommand{\dif}{\mathrm{d}}
\newcommand{\eps}{\varepsilon}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\one}{\mathbf{1}}           
\newcommand{\trans}{\mathsf{T}}
\newcommand{\Ent}{\mathsf{H}}           
\newcommand{\Fac}{\mathcal{F}}          
\newcommand{\RG}{\Gamma}                
\newcommand{\nloc}{\nu}                 
\newcommand{\bd}{\partial}
\newcommand{\norm}[1]{\lVert#1\rVert}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\per}{per}
\DeclareMathOperator{\Var}{Var}

\newcommand{\leanabstract}{ The three theorems have been formally verified in Lean.}
\newcommand{\leanrepository}{\url{https://github.com/emmavine/asymptotic-combinatorics}}
\newcommand{\leanstatus}{Theorems~\ref{thm:graph}, \ref{thm:circle} and~\ref{thm:count} have also been proved formally, without hypotheses, in the proof assistant Lean~4 with its library Mathlib. The formal proof uses no unproved statement: everything which it needs from \cite{OF,RS,Arc}, and Br\`egman's bound, has been proved formally too. It confirms the three theorems, but it is not a transcription of Sections~\ref{sec:matchings} to~\ref{sec:proofs}: some steps are different, and the text of these sections has not been checked formally. The consequences mentioned after the theorems, the data in Section~\ref{sec:numerics} and the remarks in Section~\ref{sec:remarks} are not part of it, except that all pairs of rounds are Hamiltonian for $N\in\{4,6\}$. The formal statements are in the files \path{Challenge.lean} and \path{CircularSchedules/ArticleForm.lean} in the folder \path{circular-schedules/lean} of the repository \leanrepository; the second file contains the bound for the eigenvalues in Theorem~\ref{thm:graph}(ii), which is deduced there from the bound for the norm and from~(i).}
\newcommand{\leandeclaration}{ The formal proof was written by separate AI agents (Claude Opus~5.6 and Claude Sonnet~5.6). It was audited by an agent (Claude Opus~5.6) which had written no part of it, and which compared the formal statements with the theorems of this paper. Several proofs in Sections~\ref{sec:kernel}, \ref{sec:sample} and~\ref{sec:spectrum} were shortened by following the formal proof.}

\pdftrailerid{}
\hypersetup{pdftitle={Circular orders of the rounds of a random one-factorization},pdfauthor={Emma Vine},pdfdisplaydoctitle=true}

\begin{document}

\title[Circular orders of the rounds]{Circular orders of the rounds\\ of a random one-factorization}
\author{Emma Vine}
\email{emma.vine000@gmail.com}

\begin{abstract}
A one-factorization of the complete graph $K_N$ is a partition of its edges into $N-1$ perfect matchings, called rounds. It is called sequentially perfect if its rounds can be arranged in a circle in such a way that any two consecutive rounds form a Hamilton cycle of $K_N$. Dinitz, Dukes and Stinson constructed such one-factorizations for every even $N$. We show that almost every one-factorization of $K_N$ has this property, and that the logarithm of the number of such circular orders is $\frac12N\log N+(\log c-1)N+o(N)$, where $c=\sqrt{\pi/2}\,\e^{1/2}$. We also show that in almost every one-factorization, whichever round is left out, the others can be grouped in pairs which form Hamilton cycles. The proof studies the graph on the set of rounds in which two rounds are adjacent if they form a Hamilton cycle: with high probability all its degrees are $(1+o(1))c\sqrt N$ and all its eigenvalues except the largest are $o(\sqrt N)$.\leanabstract
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{The question}
Let $N=2n$ be even and $D=N-1$. A \emph{one-factorization} of the complete graph $K_N$ is a list $\Fac=(M_1,\dots,M_D)$ of perfect matchings such that every edge of $K_N$ lies in exactly one of them. It is the schedule of a tournament: $N$ teams meet once each in $D$ \emph{rounds} $M_1,\dots,M_D$.

The union of two rounds is a disjoint union of cycles of even length. The most connected case is that of a single cycle through all the teams. We say then that the two rounds form a \emph{Hamiltonian pair}, and we record these pairs in a graph.

\begin{definition}
The \emph{graph of Hamiltonian pairs} $\RG=\RG(\Fac)$ has the vertex set $\{1,\dots,D\}$; two rounds $i\ne k$ are adjacent if $M_i\cup M_k$ is a Hamilton cycle of $K_N$.
\end{definition}

A one-factorization is \emph{perfect} if $\RG$ is complete. A well-known conjecture of Kotzig (see \cite[Conjecture~1.1]{GS}, where it is attributed to \cite{Kot}) says that a perfect one-factorization exists for every even $N$. Dinitz, Dukes and Stinson \cite{DDS} proposed a weaker notion: a one-factorization is \emph{sequentially perfect} if its rounds can be arranged in a circle in such a way that any two consecutive rounds, including the last one and the first one, form a Hamiltonian pair. In other words, the graph $\RG$ has a Hamilton cycle. They constructed a sequentially perfect one-factorization of $K_N$ for every even $N$ \cite[Theorem~2.3]{DDS}. What happens for a typical one-factorization?

We number the rounds, but this plays no role: a set of $D$ rounds can be numbered in $D!$ ways, and the numbering does not matter for the properties considered here. So ``almost every one-factorization'' has the same meaning for ordered and for unordered one-factorizations.

\subsection{An example}\label{ss:example}
Here is a schedule for $8$ teams, in which $12$ stands for the match between the teams $1$ and $2$.
\begin{center}
\begin{minipage}[c]{0.42\textwidth}
\centering
\begin{tabular}{c|cccc}
round & \multicolumn{4}{c}{matches}\\
\hline
$1$ & $12$ & $34$ & $56$ & $78$\\
$2$ & $13$ & $24$ & $57$ & $68$\\
$3$ & $14$ & $23$ & $58$ & $67$\\
$4$ & $15$ & $26$ & $38$ & $47$\\
$5$ & $16$ & $27$ & $35$ & $48$\\
$6$ & $17$ & $28$ & $36$ & $45$\\
$7$ & $18$ & $25$ & $37$ & $46$
\end{tabular}
\end{minipage}
\begin{minipage}[c]{0.42\textwidth}
\centering
\begin{tikzpicture}[scale=1.75,every node/.style={circle,draw,fill=white,inner sep=2pt,font=\small}]
\foreach \v/\k in {1/0,5/1,3/2,6/3,2/4,4/5,7/6} \coordinate (P\v) at ({90-\k*360/7}:1);
\foreach \a/\b in {2/5,2/7,3/4,3/7,4/5,5/6,6/7} \draw[gray] (P\a)--(P\b);
\draw[line width=1.4pt] (P1)--(P5)--(P3)--(P6)--(P2)--(P4)--(P7)--cycle;
\foreach \v in {1,...,7} \node at (P\v) {$\v$};
\end{tikzpicture}
\end{minipage}
\end{center}
Rounds $1$ and $5$ form the Hamilton cycle $1\,2\,7\,8\,4\,3\,5\,6$, but rounds $1$ and $2$ form two cycles of length four, $1\,2\,4\,3$ and $5\,6\,8\,7$. The graph $\RG$ has $14$ edges, drawn on the right. The rounds can be arranged in the circle $1,5,3,6,2,4,7$ (thick lines). There are $8$ such circular orders, if we do not distinguish an order from its rotations and its reflection. If round $1$ is left out, the others can be grouped as $\{5,3\},\{6,2\},\{4,7\}$: the $24$ matches which are not in round~$1$ are divided into three Hamilton cycles.

For $N\in\{4,6\}$ all the pairs are Hamiltonian. For $N=8$ there are $6240$ one-factorizations, if the order of the rounds is forgotten, and an exact enumeration shows that $1080$ of them have no circular order; see Section~\ref{sec:numerics}. There are also arbitrarily large examples: if $N=2^k\ge8$ and the teams are the elements of the group $(\mathbb Z/2)^k$, the rounds $M_a=\{\{x,x+a\}:x\}$, $a\ne0$, form a one-factorization in which the union of any two rounds consists of cycles of length four, so that $\RG$ has no edge at all. The results below hold for \emph{almost all} one-factorizations, and cannot hold for all.

\subsection{Results}
Let $\U$ be the uniform law on the one-factorizations of $K_N$. Put
\[
 c=\sqrt{\frac\pi2}\;\e^{1/2}=2.066\ldots,\qquad p_0=\frac c{\sqrt N},\qquad d_0=Dp_0\sim c\sqrt N .
\]
Let $A$ be the adjacency matrix of $\RG$, let $\lambda_1$ be its largest eigenvalue and $\lambda_2,\dots,\lambda_D$ the other ones, with multiplicity. Let $J$ be the matrix whose entries are all equal to $1$, and let $\norm\cdot$ be the Euclidean operator norm. All limits are for $N\to\infty$ through even integers.

\begin{maintheorem}\label{thm:graph}
For every $\eps>0$, with probability $1-o(1)$ under $\U$:
\begin{enumerate}
\item[(i)] all the degrees of $\RG$ lie between $(1-\eps)d_0$ and $(1+\eps)d_0$;
\item[(ii)] $\max_{i\ge2}|\lambda_i|\le\eps d_0$, and $\norm{A-p_0J}\le\eps d_0$.
\end{enumerate}
\end{maintheorem}

In particular the number of Hamiltonian pairs is $(\frac c2+o(1))N^{3/2}$ with high probability. Part~(ii) says that the edges of $\RG$ are spread evenly: between two sets of rounds of linear size there is asymptotically the number of edges which one expects.

\begin{maintheorem}\label{thm:circle}
With probability $1-o(1)$ under $\U$, both of the following hold.
\begin{enumerate}
\item[(i)] All the rounds of $\Fac$ can be arranged in a circle in such a way that any two consecutive rounds form a Hamilton cycle of $K_N$. In other words, almost every one-factorization of $K_N$ is sequentially perfect.
\item[(ii)] For every round $i$, the $D-1$ other rounds can be grouped in pairs in such a way that each pair forms a Hamilton cycle of $K_N$. So the graph $K_N\setminus M_i$ is decomposed into $n-1$ Hamilton cycles, each of which is the union of two rounds of $\Fac$.
\end{enumerate}
\end{maintheorem}

The number $D$ is odd, so at least one round must be left out in (ii); the statement says that it can be chosen freely, even after $\Fac$ is known.

\begin{maintheorem}\label{thm:count}
Let $h(\Fac)$ be the number of circular orders as in Theorem~\textup{\ref{thm:circle}(i)}, up to rotation and reflection. There is a sequence $\eps_N\to0$ such that with probability $1-o(1)$ under $\U$
\[
 \bigl|\log h(\Fac)-D(\log d_0-1)\bigr|\le\eps_NN,\qquad\text{that is,}\qquad\log h(\Fac)=\tfrac12N\log N+(\log c-1)N+o(N).
\]
\end{maintheorem}

This is the number that one finds for a random graph of the same density: there are $\frac12(D-1)!$ circular orders of $D$ objects, and $\frac12(D-1)!\,p_0^D=\e^{D(\log d_0-1)+o(D)}$.

\subsection{Context}
\emph{Random one-factorizations.} Little was known about typical one-factorizations until recently, as Dotan and Linial noted \cite{DL}. Gould, Kelly, K\"uhn and Osthus \cite{GKKO} proved that almost all of them have a rainbow Hamilton path. In \cite{RS} we studied other statistics, among them the union of two given rounds: its law is close, in total variation, to that of the union of two disjoint uniform perfect matchings. The error is $o(1)$ without a rate, so this says nothing precise about an event of probability of order $N^{-1/2}$, such as the event that the two rounds form a Hamiltonian pair. For independent perfect matchings the asymptotic probability $\sqrt{\pi/(2N)}$ of a Hamiltonian pair is classical, and Glock and Sgueglia \cite{GS} determined the order of magnitude of the probability that a random perfect matching forms Hamiltonian pairs with several given ones.

\emph{Kotzig's conjecture.} Cheng and Sgueglia \cite{CS} recently proved that for large even $N$ there is a one-factorization of $K_N$ in which all the rounds of a set of $(1-o(1))N$ rounds are pairwise Hamiltonian: the graph $\RG$ then contains a clique with almost all the vertices. This concerns the existence of special one-factorizations. For a typical one $\RG$ is sparse, by Theorem~\ref{thm:graph}. For versions of the conjecture in random graphs see \cite{GS,GLS}.

\emph{Latin squares.} A Latin square of order $n$ is a one-factorization of $K_{n,n}$, and a pair of rows is Hamiltonian if the permutation which maps one row to the other is an $n$-cycle. Two rows of a uniformly random Latin square behave like two random rows \cite{KKMP}, and a recent preprint of Le \cite{Le}, which we have not checked and do not use, announces that the number of Hamiltonian pairs of rows is concentrated around $\frac{\e}2n$. So the corresponding graph on the rows has a bounded mean degree, about $\e$. One then expects rows which are in no Hamiltonian pair, and no analogue of Theorem~\ref{thm:circle} for the rows. The difference comes from the probability that a random object is a single cycle: it is of order $1/n$ for a permutation, and of order $N^{-1/2}$ for the union of two perfect matchings.

\emph{What is new.} To our knowledge, it had not been established that almost every one-factorization is sequentially perfect, and the degrees and the spectrum of $\RG$ had not been determined for a uniformly random one-factorization. Our search of the literature was not exhaustive.

\subsection{What the proof uses}\label{ss:inputs}
The proof is complete except for two theorems from our earlier preprints, and for classical facts.

\emph{First input: comparison with a sequential construction.} Let $\Qlaw$ be the law of the following construction: $M_{t+1}$ is chosen uniformly at random among the perfect matchings of $K_N\setminus(M_1\cup\dots\cup M_t)$. (If there is none, the construction stops with a failure. This does not happen for $t<N/2-1$, by Dirac's theorem.)

\begin{theorem}[{\cite[Section~12]{OF}}; {\cite[Theorem~1.1]{RS}}]\label{thm:entropy}
Let $b=\lfloor N^{1/200}\rfloor$, and let $\Ent=\Ent_N$ be the relative entropy of the law of $(M_1,\dots,M_{D-b})$ under $\U$ with respect to its law under $\Qlaw$. Then $\Ent_N\to0$ as $N\to\infty$.
\end{theorem}

(For Latin squares a statement of this kind was announced before by Mira \cite{Mira}, whose method is followed in \cite{OF}.)

\emph{Second input: Hamilton cycles in sparse expanding matrices.} The next definition is \cite[Definition~1.1]{Arc} in the case of a single class; our conditions (H2), (H3), (H4) are called (H3), (H4), (H5) there. Let $0<a<1$ and $\varrho_1,\varrho_2\ge1$ be real numbers and $\nloc:\mathbb N\to\mathbb N$ a function. For a matrix $W$ let $W_{S,T}$ be the submatrix with the rows in $S$ and the columns in $T$, and $\sigma_2(W)$ the second largest singular value.

\begin{definition}\label{def:admissible}
A nonnegative matrix $W$ with rows and columns indexed by a finite set $V$ is \emph{admissible at the scale $r\in\mathbb N$} if:
\begin{enumerate}
\item[(H1)] $W$ is doubly stochastic, its diagonal vanishes, and $\log|V|\le r^{\varrho_2}$;
\item[(H2)] $1-\sigma_2(W)\ge r^{-\varrho_1}$;
\item[(H3)] every nonzero entry of $W$ is at least $r^{-\varrho_2}$;
\item[(H4)] for all $C\in\mathbb N$ with $\nloc(C)\le r$ and all $S,T\subset V$ with $|S|,|T|\le r^C$, one has $\norm{W_{S,T}}\le r^{-a}$.
\end{enumerate}
\end{definition}

\begin{theorem}[{\cite[Theorem~1.3]{Arc}}]\label{thm:real}
For all $a,\varrho_1,\varrho_2$ and $\nloc$ as above there are an integer $r_0$ and a sequence $\eps_r\to0$ such that the following holds for $r\ge r_0$. If $W$ is admissible at the scale $r$, then there are at least
\[
 \exp\Bigl(-\sum_{x,y}W_{xy}\log W_{xy}-|V|-\eps_r|V|\Bigr)
\]
cyclic permutations $\sigma$ of $V$, with a single cycle, such that $W_{x,\sigma x}>0$ for all $x$.
\end{theorem}

(Theorem~1.3 of \cite{Arc} provides a probability law on these permutations whose entropy is at least the quantity in the exponent; the entropy is at most the logarithm of the number of permutations.)

\begin{remark}
Condition (H2) means that for all functions $f,g$ on $V$ there is a real number $\omega$ with
\[
 r^{-\varrho_1}\Bigl(\sum_x(f_x-\omega)^2+\sum_y(g_y-\omega)^2\Bigr)\le\sum_{x,y}W_{xy}(f_x-g_y)^2 .
\]
This is the form which is used in the formal version of \cite{Arc}. The number $\omega$ depends on $f$ and $g$.
\end{remark}

\emph{Classical facts.} We use Dirac's theorem, Chernoff's inequality, the max-flow min-cut theorem and Br\`egman's bound for permanents \cite{Br}.

\leanstatus

\subsection{Organisation and notation}
Section~\ref{sec:idea} explains the proof. Section~\ref{sec:matchings} counts perfect matchings of nearly complete graphs, Section~\ref{sec:kernel} computes the probability of a circle of Hamiltonian pairs, and Section~\ref{sec:sample} studies a sample of $N^{0.65}$ rounds under $\Qlaw$. Section~\ref{sec:degrees} determines the degrees, and Section~\ref{sec:spectrum} deduces Theorem~\ref{thm:graph}. Section~\ref{sec:cycles} contains a deterministic statement on Hamilton cycles, from which Theorems~\ref{thm:circle} and~\ref{thm:count} follow in Section~\ref{sec:proofs}. Section~\ref{sec:numerics} gives numerical data and Section~\ref{sec:remarks} some remarks.

The letters $C$ and $c'$ denote positive absolute constants, which may change from line to line, and $N$ is assumed to be large. The number $(N-1)!!=(N-1)(N-3)\cdots1$ is the number of perfect matchings of $K_N$. A \emph{uniform matching} is a uniformly random perfect matching of $K_N$.

\section{The idea of the proof}\label{sec:idea}

\subsection{Reduction to the graph of Hamiltonian pairs}
Theorems~\ref{thm:circle} and~\ref{thm:count} are statements on the Hamilton cycles of the graph $\RG$. A graph with $D$ vertices, all of whose degrees are close to $d_0$ and whose nontrivial eigenvalues are small compared with $d_0$, has Hamilton cycles, and about as many as a random graph of the same density. So the main task is Theorem~\ref{thm:graph}, which describes the degrees and the eigenvalues of $\RG$.

\subsection{The difficulty, and exchangeability}
Under the sequential law $\Qlaw$ the first rounds are almost independent uniform matchings, conditioned to be disjoint, and everything can be computed. The uniform law $\U$ is close to $\Qlaw$ by Theorem~\ref{thm:entropy}, but only up to an error $o(1)$ without a rate, and the theorem says nothing about the last $b$ rounds. On the other hand, under $\U$ the rounds are \emph{exchangeable}: the law does not change if they are permuted. So every set of rounds can be moved to the front, and it suffices to understand properties which involve only a part of the rounds at a time. This works for the degrees and for the eigenvalues, for two different reasons.

\subsection{Degrees}
We cut the set of rounds into $\log^2N$ blocks and count the neighbours of a round $i$ in a block. Given the past, under $\Qlaw$ each new round is a neighbour of $i$ with probability close to $p_0$. This follows from a comparison between perfect matchings which are images of each other by the symmetries of the reference matching $M_i$ (Lemma~\ref{lem:one}). So the number of neighbours of $i$ in the block is concentrated, with a probability of failure at most $\exp(-N^{0.4})$. A small relative entropy turns an exponentially small probability under $\Qlaw$ into a small probability under $\U$ with an \emph{explicit} bound: for an event $\mathcal E$ determined by the first $D-b$ rounds,
\begin{equation}\label{eq:transfer}
 \U(\mathcal E)\le\frac{\Ent+\log2}{\log(1/\Qlaw(\mathcal E))} .
\end{equation}
Indeed, if $u=\U(\mathcal E)$ and $q=\Qlaw(\mathcal E)$, then the relative entropy does not increase when only the indicator of $\mathcal E$ is observed, so $\Ent\ge u\log\frac uq+(1-u)\log\frac{1-u}{1-q}\ge u\log\frac1q-\log2$. (If $q=0$, then $u=0$.) So the failure probability is $O(N^{-0.4})$ under $\U$, which is small enough to sum over all the pairs of blocks.

\subsection{Eigenvalues}
The trace of $A^{10}$ counts closed walks of length $10$. It would suffice to know, essentially, that ten given rounds form a circle of Hamiltonian pairs with probability $(1+o(1))p_0^{10}$ under $\U$. But this event has probability about $N^{-5}$, and Theorem~\ref{thm:entropy} does not see such small probabilities. We therefore work with a \emph{sample} of about $N^{0.65}$ rounds. For so few rounds the law $\Qlaw$ is uniform up to a factor $1+o(1)$, not only on average but for each possible value (Corollary~\ref{cor:uniform}), and the expected trace can be computed under $\Qlaw$. It shows that with high probability the adjacency matrix of the sample has only one large singular value. This is an event of probability $1-o(1)$, so it passes to $\U$. Finally, if $A$ had a second large eigenvalue, it would be visible in a random sample, because the eigenvectors are not concentrated on few rounds (Section~\ref{sec:spectrum}).

Why a sample of $N^{0.65}$ rounds, and ten steps? Let $s$ be the size of the sample; it must be less than $N^{2/3}$ for the law to be uniform. The degrees in the sample are about $sp_0\approx sN^{-1/2}$, and the closed walks which go back and forth along a tree of $k$ edges contribute $s(sp_0)^k$ to the trace of order $2k$. This is smaller than the main term $(sp_0)^{2k}$ if $s\ll(sN^{-1/2})^k$, that is, $s\gg N^{k/(2k-2)}$. The exponent $k/(2k-2)$ is less than $\frac23$ only for $k\ge5$, and for $k=5$ it is $\frac58=0.625$.

\subsection{Closing a circle}
To compute the probability of a circle of Hamiltonian pairs, we choose its rounds one after the other. As long as each new round has to form a Hamiltonian pair with \emph{one} earlier round, the conditional probability is close to $p_0$, by Lemma~\ref{lem:one}. The difficulty is the last round, which has to be adjacent to two earlier ones. We therefore choose the last two rounds together. Each of them has to belong to a certain set, whose size is known, and they have to form a Hamiltonian pair with each other. The number of Hamiltonian pairs between two sets of perfect matchings is as expected if the operator $R$ with the kernel $\frac1p\ind[M\cup B\text{ is a Hamilton cycle}]$, on the space of functions of perfect matchings, has only one large eigenvalue; here $p$ is the probability for two independent uniform matchings.

The constant functions have the eigenvalue $1$. The other eigenvalues are small, because of the symmetries: the symmetric group acts on the matchings and commutes with $R$, and an elementary argument shows that the other eigenspaces have dimension at least $\binom n2$. Since the sum of the squares of the eigenvalues is $\tr R^2=1/p$, of order $\sqrt N$, these eigenvalues are $O(N^{-3/4})$ (Lemma~\ref{lem:kernel}). This is just good enough: an error $O(N^{-1/2})$ would not be.

The argument uses that a perfect matching is fixed by an odd permutation, the exchange of the two ends of one of its edges. For permutations instead of perfect matchings, that is, for the rows of Latin squares, there is an obstruction: an $n$-cycle has a prescribed sign, and the signature is an eigenvector with an eigenvalue of modulus $1$.

\subsection{Hamilton cycles}
Theorem~\ref{thm:real} cannot be applied to the matrix $A/d_0$. By (H4) and (H1) the scale $r$ is so small that every fixed power of $r$ is less than $|V|$, while (H3) would require $r^{\varrho_2}\ge d_0\approx\sqrt{|V|}$. We therefore keep every edge of $\RG$ with a small probability $\theta$, so that the degrees become about $\log^3N$. The sparse graph satisfies the hypotheses at the scale $r\approx\log N$, after a small correction of the weights, and Theorem~\ref{thm:real} gives a lower bound for the number of its Hamilton cycles. The expectation of this number is $\theta^D$ times the number of Hamilton cycles of $\RG$, and this gives a lower bound of the right order for the latter (Proposition~\ref{prop:cycles}).

\section{Perfect matchings of nearly complete graphs}\label{sec:matchings}

For a graph $G$ let $Z(G)$ be the number of its perfect matchings. If $Z(G)>0$ and $e$ is an edge of $G$, let $\pi_G(e)$ be the probability that a uniformly random perfect matching of $G$ contains $e$. We write $N_G(v)$ for the set of neighbours of $v$, and $G-V'$ for the graph obtained by deleting the vertices of $V'$.

\begin{lemma}\label{lem:ratio}
Let $0\le t\le N^{2/3}$ and $j=N-1-t$. Let $F$ be a $t$-regular graph on $[N]$ and $M_0$ a perfect matching of $K_N$ which is disjoint from $F$. Then
\[
 \frac{Z(K_N\setminus(F\cup M_0))}{Z(K_N\setminus F)}=g_N(t)\Bigl(1+O\Bigl(\frac{t+1}{N^2}\Bigr)\Bigr),\qquad g_N(t)=\prod_{i=0}^{n-1}\Bigl(1-\frac1{j+2i/j}\Bigr).
\]
If $t$ is bounded, then $g_N(t)=\e^{-1/2}(1+O(\frac1N))$.
\end{lemma}

The important point is that the main term does not depend on $F$.

\begin{proof}
We remove the edges $e_1,\dots,e_n$ of $M_0$ one after the other. Let $G_i=K_N\setminus(F\cup\{e_1,\dots,e_i\})$. The quotient on the left is $\prod_{i=0}^{n-1}(1-\pi_{G_i}(e_{i+1}))$. So it suffices to show that
\begin{equation}\label{eq:edge}
 \frac1{\pi_{G_i}(uv)}=j+\frac{2i}j+O\Bigl(\frac{t+1}N\Bigr)\qquad\text{for }uv=e_{i+1} :
\end{equation}
then $1-\pi_{G_i}(e_{i+1})=\bigl(1-\frac1{j+2i/j}\bigr)\bigl(1+O(\frac{t+1}{N^3})\bigr)$, and we take the product over $i$. All the graphs which occur in the proof have at most $N$ vertices and minimum degree at least $N-O(N^{2/3})$, so they have perfect matchings by Dirac's theorem, if their number of vertices is even.

\emph{An identity.} Let $G$ be a graph, $u$ a vertex, and $v\ne v'$ two neighbours of $u$. Put
\[
 X'=N_G(v')\setminus(N_G(v)\cup\{v\}),\qquad X=N_G(v)\setminus(N_G(v')\cup\{v'\}).
\]
If a perfect matching $M$ contains $uv$ and $v'x$ with $x\in N_G(v)$, then $M-uv-v'x+uv'+vx$ is a perfect matching which contains $uv'$ and $vx$ with $x\in N_G(v')$. This is a bijection, so
\begin{equation}\label{eq:switch}
 \pi_G(uv)(1-\zeta')=\pi_G(uv')(1-\zeta),\qquad \zeta'=\sum_{x\in X'}\pi_{G-\{u,v\}}(v'x),\quad \zeta=\sum_{x\in X}\pi_{G-\{u,v'\}}(vx),
\end{equation}
because $\zeta'$ is the conditional probability, given $uv\in M$, that the partner of $v'$ is not in $N_G(v)$, and similarly for $\zeta$. Moreover $|X'|-|X|=\deg v'-\deg v$.

\emph{First estimate.} We show that
\begin{equation}\label{eq:first}
 j\,\pi_G(xy)=1+O\bigl(\tfrac1N\bigr)\quad\text{for every edge $xy$ of $G=G_i-V'$, where $|V'|\in\{0,2\}$.}
\end{equation}
For $0\le m\le4$ let $\eta_m$ be the supremum of $|j\pi_G(xy)-1|$ over all $i$, all sets $V'$ of $2m$ vertices and all edges $xy$ of $G=G_i-V'$. Given a perfect matching $M$ of $G$ which contains $xy$, there are at least $N/2$ ordered pairs $(z,w)$ with $zw\in M\setminus\{xy\}$ and such that $xz$ and $yw$ are edges of $G$, and $M-xy-zw+xz+yw$ determines $(z,w)$ and $M$, if $x$ and $y$ are given. So $\pi_G(xy)\le2/N$, and $\eta_m\le C$. Now consider \eqref{eq:switch} in $G=G_i-V'$, with $|V'|=2m$ and $m\le3$. The degrees are $j+O(1)$, and $X$ and $X'$ have at most $t+1$ elements, since every vertex has at most $t+1$ non-neighbours. So
\[
 \zeta\le\frac{C(t+1)}N,\qquad|\zeta'-\zeta|\le\frac CN+\frac{C(t+1)}N\,\eta_{m+1} .
\]
Hence $\pi_G(uv')/\pi_G(uv)=1+O(|\zeta'-\zeta|)$. The sum of $\pi_G(uv')$ over all the neighbours $v'$ of $u$ is $1$. So $1/\pi_G(uv)=j(1+O(\frac1N+|\zeta'-\zeta|))$, that is,
\[
 \eta_m\le\frac CN+\frac{C(t+1)}N\,\eta_{m+1}\qquad(m\le3).
\]
As $(t+1)/N\le2N^{-1/3}$, three steps give $\eta_1\le\frac CN+C(N^{-1/3})^3\eta_4\le\frac CN$, and then $\eta_0\le\frac CN$. This is \eqref{eq:first}.

\emph{Proof of \eqref{eq:edge}.} In $G_i$ the degree of a vertex $x$ is $j-\gamma(x)$, where $\gamma(x)=1$ if $x$ belongs to one of the edges $e_1,\dots,e_i$, and $\gamma(x)=0$ otherwise. In particular $\gamma(u)=\gamma(v)=0$. We apply \eqref{eq:switch} to $G=G_i$ and use \eqref{eq:first} in $G_i-\{u,v\}$ and $G_i-\{u,v'\}$:
\[
 \zeta'-\zeta=\frac{|X'|-|X|}j+O\Bigl(\frac{t+1}{N^2}\Bigr)=-\frac{\gamma(v')}j+O\Bigl(\frac{t+1}{N^2}\Bigr),\qquad \zeta=O\Bigl(\frac{t+1}N\Bigr),
\]
so
\[
 \frac{\pi_{G_i}(uv')}{\pi_{G_i}(uv)}=\frac{1-\zeta'}{1-\zeta}=1-\frac{\zeta'-\zeta}{1-\zeta}=1+\frac{\gamma(v')}j+O\Bigl(\frac{t+1}{N^2}\Bigr).
\]
We sum over the $j$ neighbours $v'$ of $u$. Of the $2i$ vertices of $e_1,\dots,e_i$, all are neighbours of $u$ in $G_i$ except at most $t$ of them, which are neighbours of $u$ in $F$. So $\sum_{v'}\gamma(v')=2i+O(t)$, and \eqref{eq:edge} follows.

If $t$ is bounded, each of the $n=N/2$ factors of $g_N(t)$ is $1-\frac1N+O(\frac1{N^2})$. This gives the last assertion.
\end{proof}

\begin{corollary}\label{cor:uniform}
\begin{enumerate}
\item[(a)] Let $1\le\ell\le N^{2/3}$. Under $\Qlaw$ all the $\ell$-tuples of disjoint perfect matchings have the same probability to be $(M_1,\dots,M_\ell)$, up to a factor $1+O(\ell^3/N^2)$.
\item[(b)] Let $k$ be fixed, and let $\U_k$ be the uniform law on the $k$-tuples of disjoint perfect matchings of $K_N$. If $\ell^3/N^2\to0$, then for all distinct $i_1,\dots,i_k\le\ell$ the law of $(M_{i_1},\dots,M_{i_k})$ under $\Qlaw$ has a density $1+O(\ell^3/N^2)$ with respect to $\U_k$.
\end{enumerate}
\end{corollary}
\begin{proof}
If $F_t$ is the union of $t\le\ell$ disjoint perfect matchings, we apply Lemma~\ref{lem:ratio} to these matchings one after the other. We get
\[
 Z(K_N\setminus F_t)=z_N(t)\Bigl(1+O\Bigl(\frac{t(t+1)}{N^2}\Bigr)\Bigr),\qquad z_N(t)=(N-1)!!\prod_{i=0}^{t-1}g_N(i).
\]
The probability in (a) is $\prod_{t<\ell}Z(K_N\setminus F_t)^{-1}=\bigl(1+O(\ell^3/N^2)\bigr)\prod_{t<\ell}z_N(t)^{-1}$. For (b), by (a) we may replace $\Qlaw$ by the uniform law on $\ell$-tuples of disjoint matchings, at the cost of such a factor. This law is exchangeable, so we may consider the first $k$ matchings. The number of ways to extend them to an $\ell$-tuple is $\prod_{k\le t<\ell}z_N(t)(1+O(\frac{t(t+1)}{N^2}))$, which is constant up to a factor $1+O(\ell^3/N^2)$.
\end{proof}

Finally we record the probability $p$ that a uniform matching forms a Hamilton cycle with a given perfect matching $M$. The matchings with this property are obtained by putting the $n$ edges of $M$ in a cyclic order and by choosing their directions, up to reversal of the whole. So their number is $2^{n-1}(n-1)!$, and by Stirling's formula
\begin{equation}\label{eq:p}
 p=\frac{2^{n-1}(n-1)!}{(N-1)!!}=\sqrt{\frac\pi{2N}}\Bigl(1+O\Bigl(\frac1N\Bigr)\Bigr),\qquad p\,\e^{1/2}=p_0\Bigl(1+O\Bigl(\frac1N\Bigr)\Bigr).
\end{equation}
Let $\delta$ be the probability that a uniform matching is disjoint from $M$. By Lemma~\ref{lem:ratio} with $t=0$,
\begin{equation}\label{eq:delta}
 \delta=\frac{Z(K_N\setminus M)}{(N-1)!!}=\e^{-1/2}\Bigl(1+O\Bigl(\frac1N\Bigr)\Bigr).
\end{equation}
Two matchings which form a Hamilton cycle are disjoint. So a uniformly random perfect matching \emph{which is disjoint from $M$} forms a Hamilton cycle with $M$ with probability $p/\delta=p_0(1+O(\frac1N))$. This is where $p_0$ comes from.

\section{Hamiltonian pairs and circles}\label{sec:kernel}

\subsection{One new round}

\begin{lemma}\label{lem:one}
Let $\beta\ge1$ with $\beta\log N\le N$. Let $F$ be a graph on $[N]$ of maximum degree at most $\beta$ which contains a perfect matching $M$, and let $B$ be uniformly distributed among the perfect matchings of $K_N$ which are disjoint from $F$. Then
\[
 \PP(M\cup B\text{ is a Hamilton cycle})=p_0\Bigl(1+O\Bigl(\frac{\beta\log N}N\Bigr)\Bigr).
\]
\end{lemma}

So the edges of $F$ which are not in $M$ have almost no influence.

\begin{proof}
Let $\pi$ be a uniformly random element of the group of the permutations of $[N]$ which map $M$ to itself. It permutes the edges of $M$ and may exchange the two ends of each of them. For a perfect matching $B_0$ disjoint from $M$ let
\[
 a(B_0)=\PP(\pi B_0\cap F=\emptyset).
\]

\emph{Step 1. If $a(B_0)>0$ and if $x,y$ belong to two different edges of $M$, then}
\begin{equation}\label{eq:rename}
 \PP\bigl(\pi(x)\pi(y)\in F\bigm|\pi B_0\cap F=\emptyset\bigr)\le C\frac\beta N .
\end{equation}
We call $\pi$ \emph{admissible} if $\pi B_0\cap F=\emptyset$. Fix a direction of every edge of $M$. Let $x'$ be the partner of $x$ in $M$. Given an admissible $\pi$ and an edge $zz'$ of $M$ which contains neither $x$ nor $y$, where $z$ plays the same role as $x$ (both are first ends or both are second ends), let $\pi'$ be the permutation obtained from $\pi$ by exchanging the images of $x$ and $z$, and those of $x'$ and $z'$. We count the edges $zz'$ for which $\pi'$ is admissible. We leave out the at most two edges $zz'$ which are joined to $xx'$ by an edge of $B_0$. For the others only four edges of $B_0$ have a new image.
\begin{itemize}
\item The edges of $B_0$ at $x$ and at $x'$: their other ends $w$ keep their images. The new image of the edge at $x$ is $\pi(z)\pi(w)$. It is in $F$ for at most $\beta$ values of $\pi(z)$, so for at most $\beta$ choices of $zz'$. The same holds for $x'$.
\item The edges of $B_0$ at $z$ and at $z'$: the new image of the edge at $z$ is $\pi(x)\pi(w)$, where $w$ is the partner of $z$ in $B_0$. It is in $F$ for at most $\beta$ values of $w$, and $w$ determines $z$. The same holds for $z'$.
\end{itemize}
So $\pi'$ is admissible for at least $n-4-4\beta\ge N/4$ choices of $zz'$. Conversely, let $\pi'$ be admissible. If it comes from an admissible $\pi$ with $\pi(x)\pi(y)\in F$, then $\pi(y)=\pi'(y)$ and $\pi(x)=\pi'(z)$, so $\pi'(z)$ is one of the at most $\beta$ neighbours of $\pi'(y)$ in $F$, and there are at most $\beta$ possible $z$. Counting the pairs $(\pi,\pi')$ in two ways gives \eqref{eq:rename} with $C=4$.

\emph{Step 2. Comparison of cycle types.} Suppose that $B_1$ is obtained from $B_0$ by replacing two edges by two others on the same four vertices, and that $B_0$ and $B_1$ are both disjoint from $M$. If $\pi$ is admissible for $B_0$ and if the images of the two new edges are not in $F$, then it is admissible for $B_1$. The two new edges are not in $M$, so \eqref{eq:rename} gives $a(B_1)\ge(1-C\frac\beta N)a(B_0)$, and we may exchange $B_0$ and $B_1$.

Suppose that $M\cup B_0$ has $k$ components. Choose an edge of $B_0$ in each of two components and replace the two edges by two others which join these components. This merges the two components into one cycle, and the new edges are not in $M$. After $k-1$ such steps we arrive at a matching which forms a Hamilton cycle with $M$. All the matchings with this property are images of each other under the group, so they have the same value $a_H$ of $a$. Hence
\begin{equation}\label{eq:types}
 \e^{-C\beta k/N}\le\frac{a(B_0)}{a_H}\le\e^{C\beta k/N}.
\end{equation}
Here $a_H>0$, because the complement of $F$ has a perfect matching by Dirac's theorem, and $a>0$ for this matching.

\emph{Step 3. Conclusion.} Let now $B_0$ be uniformly distributed among the perfect matchings which are disjoint from $M$, and independent of $\pi$. Then $\pi B_0$ has the same law as $B_0$, and $B$ has the law of $\pi B_0$ conditioned on $\pi B_0\cap F=\emptyset$. Therefore
\[
 \PP(M\cup B\text{ is a Hamilton cycle})=\PP(M\cup B_0\text{ is a Hamilton cycle})\cdot\frac{a_H}{\E\,a(B_0)} .
\]
The first factor is $p/\delta=p_0(1+O(\frac1N))$. It remains to average \eqref{eq:types}. For a uniform matching $B_0'$, without any condition, let $k$ be the number of components of $M\cup B_0'$, where a common edge is a component. We reveal $B_0'$ edge by edge. Suppose that the edges of $M$ and those already revealed form $i$ open paths, besides closed components. The partner of a free end is uniformly distributed among the $2i-1$ other free ends, and exactly one choice, the other end of the same path, closes a component. In both cases $i-1$ open paths remain. So for $w>0$
\[
 \E\,w^k=\prod_{i=1}^n\Bigl(1+\frac{w-1}{2i-1}\Bigr).
\]
For $w=\e^{C\beta/N}$ we have $w-1=O(\beta/N)$, so $\E(w^k-1)=O(\frac{\beta\log N}N)$. This is still true if we condition on $B_0'\cap M=\emptyset$, because $w^k-1\ge0$ and the condition has probability at least $\frac12$. Since $1-w^{-k}\le w^k-1$, we get $\E\,a(B_0)=a_H(1+O(\frac{\beta\log N}N))$ from \eqref{eq:types}.
\end{proof}

\subsection{The operator of Hamiltonian pairs}\label{ss:operator}
Let $\Omega$ be the set of perfect matchings of $K_N$ and $\mu$ the uniform probability on $\Omega$. Let $R$ be the operator on $L^2(\mu)$ with
\[
 (Rf)(M)=\int R(M,B)f(B)\,\dif\mu(B),\qquad R(M,B)=\frac1p\,\ind[M\cup B\text{ is a Hamilton cycle}].
\]
It is symmetric, and $R1=1$ by the definition of $p$. Moreover
\begin{equation}\label{eq:trace}
 \tr R^2=\iint R(M,B)^2\,\dif\mu(M)\dif\mu(B)=\frac1p .
\end{equation}

\begin{lemma}\label{lem:kernel}
Every eigenvalue $\lambda$ of $R$ on the orthogonal complement of the constant functions satisfies
\[
 \lambda^2\le\frac2{p\,n(n-1)},\qquad\text{so}\qquad|\lambda|\le CN^{-3/4}.
\]
Consequently, for all sets $\mathcal X,\mathcal Y\subset\Omega$ the number of pairs $(M,B)\in\mathcal X\times\mathcal Y$ such that $M\cup B$ is a Hamilton cycle is
\[
 p\,|\mathcal X||\mathcal Y|+O\bigl(p\,N^{-3/4}\,|\Omega|\sqrt{|\mathcal X||\mathcal Y|}\,\bigr).
\]
\end{lemma}

\begin{proof}
Let $L\ne\{0\}$ be the space of the eigenfunctions for $\lambda$ which are orthogonal to the constants. We show that
\begin{equation}\label{eq:mult}
 \dim L\ge\binom n2 .
\end{equation}
Then $\binom n2\lambda^2\le\tr R^2=\frac1p$, and the first statement follows from \eqref{eq:p}.

The permutations of $[N]$ act on $\Omega$, and on functions by $(\pi f)(B)=f(\pi^{-1}B)$. They preserve $\mu$ and commute with $R$, so they map $L$ to itself. The idea is to construct in $L$ a function which changes sign under exactly two of $n$ given disjoint transpositions.

Let $f\in L$, $f\ne0$. It is not constant, and every perfect matching can be mapped to every other one by a product of transpositions. So there is a transposition $(a\,b)$ which does not fix $f$. The function $f_1=f-(a\,b)f$ belongs to $L$, is not $0$, and satisfies $(a\,b)f_1=-f_1$. Let $B$ be a matching with $f_1(B)\ne0$. Then $ab\notin B$, since otherwise $(a\,b)B=B$ and $f_1(B)=-f_1(B)$. Let $x$ and $y$ be the partners of $a$ and $b$ in $B$. The product $(a\,b)(x\,y)$ exchanges the edges $ax$ and $by$ of $B$, so it maps $B$ to itself, and $(x\,y)B=(a\,b)B$. Put $f_2=f_1-(x\,y)f_1$. This function changes sign under $(x\,y)$, and also under $(a\,b)$, which commutes with $(x\,y)$. It is not $0$, because
\[
 f_2(B)=f_1(B)-f_1\bigl((a\,b)B\bigr)=2f_1(B).
\]
Finally let $\tau_3,\dots,\tau_n$ be the transpositions of the two ends of each of the $n-2$ other edges of $B$. They fix $B$. We replace $f_2$ successively by $f_2+\tau_if_2$ for $i=3,\dots,n$. The value at $B$ is doubled each time. We arrive at a function $f_3\in L$, $f_3\ne0$, which changes sign under $\tau_1=(a\,b)$ and $\tau_2=(x\,y)$ and is fixed by $\tau_3,\dots,\tau_n$.

The transpositions $\tau_1,\dots,\tau_n$ are disjoint, and any permutation of them can be obtained by conjugation with a permutation of $[N]$. So for every pair $\{i,k\}\subset\{1,\dots,n\}$ there is a function $f_{ik}\ne0$ in $L$ which changes sign under $\tau_i$ and $\tau_k$ and is fixed by the $n-2$ others. Two of these functions belong to different eigenvalues of some $\tau_i$, which is a symmetric operator, so they are orthogonal. This proves \eqref{eq:mult}.

For the last statement let $f$ and $g$ be the indicators of $\mathcal X$ and $\mathcal Y$. The number of pairs is $p|\Omega|^2\langle f,Rg\rangle$. We subtract the means of $f$ and $g$; the constants contribute $p|\mathcal X||\mathcal Y|$, and the rest is at most $p|\Omega|^2\cdot CN^{-3/4}\norm f\norm g$ with $\norm f^2=|\mathcal X|/|\Omega|$ and $\norm g^2=|\mathcal Y|/|\Omega|$.
\end{proof}

For $N\in\{8,10\}$ the second largest eigenvalue of $R$ in modulus is $-1/(N-2)$, with multiplicity $N(N-3)/2$; see Section~\ref{sec:numerics}. So the bound $N^{-3/4}$ is probably not optimal, but the order of the multiplicity in \eqref{eq:mult} is right in these cases.

\subsection{Circles of Hamiltonian pairs}
Recall that $\U_k$ is the uniform law on the $k$-tuples of disjoint perfect matchings.

\begin{proposition}\label{prop:circle}
Let $k\ge3$ be fixed, and let $(B_1,\dots,B_k)$ have the law $\U_k$. The probability that $B_i\cup B_{i+1}$ is a Hamilton cycle for $i=1,\dots,k$, with $B_{k+1}=B_1$, is $(1+o(1))p_0^k$.
\end{proposition}

\begin{proof}
By Corollary~\ref{cor:uniform}(b) with $\ell=k$, we may choose $B_1,\dots,B_k$ one after the other, each one uniformly among the perfect matchings which are disjoint from the previous ones: this changes probabilities only by a factor $1+o(1)$. By Lemma~\ref{lem:one}, for $i\le k-3$ the matching $B_{i+1}$ forms a Hamilton cycle with $B_i$ with probability $(1+o(1))p_0$, given $B_1,\dots,B_i$. So $B_1,\dots,B_{k-2}$ form a path of Hamiltonian pairs with probability $(1+o(1))p_0^{k-3}$.

Suppose that this is the case, and let $F=B_1\cup\dots\cup B_{k-2}$. Among the perfect matchings which are disjoint from $F$, let $\mathcal X$ be the set of those which form a Hamilton cycle with $B_{k-2}$, and $\mathcal Y$ the set of those which form a Hamilton cycle with $B_1$. (For $k=3$ the two sets are equal.) We have to choose $B_{k-1}\in\mathcal X$ and $B_k\in\mathcal Y$ which form a Hamilton cycle; they are then disjoint. Let $z=Z(K_N\setminus F)$. By Lemma~\ref{lem:one} both sets have $(1+o(1))p_0z$ elements, and $z\ge c'|\Omega|$ by Lemma~\ref{lem:ratio}. So in Lemma~\ref{lem:kernel} the main term $p|\mathcal X||\mathcal Y|$ is of order $pN^{-1}|\Omega|^2$ and the error term is $O(pN^{-3/4-1/2}|\Omega|^2)$, which is smaller by a factor $N^{1/4}$. The number of good choices of $(B_{k-1},B_k)$ is therefore $(1+o(1))\,p\,p_0^2z^2$. By Lemma~\ref{lem:ratio} the number of all choices is $z\cdot(1+o(1))\e^{-1/2}z$. The quotient is $(1+o(1))\,p\,\e^{1/2}p_0^2=(1+o(1))p_0^3$, and the product with the first factor is $(1+o(1))p_0^k$.
\end{proof}

\section{A sample of the rounds}\label{sec:sample}

Let $s=\lfloor N^{0.65}\rfloor$, and let $A_s$ be the adjacency matrix of the graph induced by $\RG$ on the rounds $1,\dots,s$. Let $\sigma_1\ge\sigma_2\ge\dots\ge\sigma_s$ be its singular values, that is, the moduli of its eigenvalues. Put $d_s=sp_0$, the expected degree in the sample; it is of order $N^{0.15}$.

\begin{proposition}\label{prop:sample}
$\E_\Qlaw\sum_{i\ge2}\sigma_i^{10}=o(d_s^{10})$.
\end{proposition}

\begin{proof}
The sum $\sum_{i\ge1}\sigma_i^{10}=\tr A_s^{10}$ is the number of closed walks of length ten in the sample. We compute its expectation. Corollary~\ref{cor:uniform}(b) applies with $\ell=s$, since $s^3/N^2\le N^{-0.05}$. So for a bounded number $l$ of given distinct rounds, probabilities may be computed under $\U_l$, up to a factor $1+o(1)$.

\emph{Ten distinct rounds.} There are at most $s^{10}$ choices, and by Proposition~\ref{prop:circle} the contribution is at most $(1+o(1))s^{10}p_0^{10}=(1+o(1))d_s^{10}$.

\emph{Repeated rounds.} Otherwise the walk visits $l\le9$ distinct rounds, and its edges form a connected graph $Q$ on them. There are boundedly many types, and for each of them at most $s^l$ choices of the rounds.

Suppose first that $Q$ contains a cycle. We order the rounds in such a way that those of the cycle come first and that each of the following ones is adjacent in $Q$ to an earlier one. We choose the rounds one after the other in this order, as in the proof of Proposition~\ref{prop:circle}. By this proposition for the cycle, and by Lemma~\ref{lem:one} for each of the other rounds, given the earlier ones, the probability that the edges of $Q$ are Hamiltonian pairs is at most $(1+o(1))p_0^l$. So the contribution is $O(s^lp_0^l)=O(d_s^9)$.

Suppose now that $Q$ is a tree. By Lemma~\ref{lem:one} the probability is $(1+o(1))p_0^{l-1}$. The closed walk uses each edge of $Q$ at least twice, so $l-1\le5$, and the contribution is $O(s^lp_0^{l-1})=O(s\,d_s^5)$. Here $s\le N^{0.65}$, while $d_s^5$ is of order $N^{0.75}$, so this is $O(N^{-0.1}d_s^{10})$.

In total $\E_\Qlaw\sum_{i\ge1}\sigma_i^{10}\le(1+o(1))d_s^{10}$.

\emph{The first singular value.} Let $\one$ be the vector of ones. Then $\sigma_1\ge\frac1s\one^\trans A_s\one$. By Corollary~\ref{cor:uniform}(b) and the end of Section~\ref{sec:matchings}, each entry of $A_s$ outside the diagonal is $1$ with probability $(1+o(1))p_0$. So $\E_\Qlaw\sigma_1\ge(1-o(1))d_s$, and by Jensen's inequality $\E_\Qlaw\sigma_1^{10}\ge(1-o(1))d_s^{10}$. We subtract this from the previous bound.
\end{proof}

\section{All the degrees}\label{sec:degrees}

\begin{proposition}\label{prop:degrees}
For every $\eps>0$, with probability $1-o(1)$ under $\U$ all the degrees of $\RG$ lie between $(1-\eps)d_0$ and $(1+\eps)d_0$.
\end{proposition}

\begin{proof}
Let $\eps\le1$. Cut the set $\{1,\dots,D\}$ of rounds into $L=\lceil\log^2N\rceil$ intervals (\emph{blocks}) whose sizes differ by at most one.

\emph{Two different blocks $I,I'$.} We want to show that with high probability every $i\in I$ has between $(1-\frac\eps2)|I'|p_0$ and $(1+\frac\eps2)|I'|p_0$ neighbours in $I'$. Under $\U$ the rounds are exchangeable, so we may assume that $I$ consists of the first rounds and $I'$ of the following ones. We bound the probability of failure under $\Qlaw$. Let $i\in I$. When a round of $I'$ is chosen, it is uniformly distributed among the perfect matchings which are disjoint from the union $F$ of the previous rounds. This graph contains $M_i$ and has degree at most $3D/L$. By Lemma~\ref{lem:one} the conditional probability that the new round is a neighbour of $i$ is $p_0(1+O(\frac1{\log N}))$. So the number of neighbours of $i$ in $I'$ is a sum of $|I'|$ indicators whose conditional probabilities, given the past, are all in this range, and it lies between two binomial variables in the stochastic order. By Chernoff's inequality the probability of failure for some $i\in I$ is at most
\[
 2N\exp\bigl(-c'\eps^2|I'|p_0\bigr)\le\exp(-N^{0.4}).
\]
By \eqref{eq:transfer} the probability of failure under $\U$ is $O(N^{-0.4})$. There are at most $L^2$ pairs of blocks, so with probability $1-o(1)$ there is no failure.

\emph{Inside a block $I$.} In the same way, under $\Qlaw$, with probability at least $1-\exp(-N^{0.4})$ every $i\in I$ has at most $4|I|p_0$ neighbours $k\in I$ with $k>i$. By \eqref{eq:transfer} this holds under $\U$ with probability $1-O(N^{-0.4})$. By exchangeability we may reverse the order of the rounds in $I$, so the same is true for the neighbours $k<i$. So, with probability $1-o(1)$, for all blocks each $i\in I$ has at most $8|I|p_0=O(d_0/L)=o(d_0)$ neighbours in its own block.

We add the contributions of all the blocks.
\end{proof}

\section{From the sample to the whole graph}\label{sec:spectrum}

\begin{proposition}\label{prop:spectrum}
For every $\eps>0$, with probability $1-o(1)$ under $\U$ one has $|\lambda_i|\le\eps d_0$ for all $i\ge2$.
\end{proposition}

\begin{proof}
We may assume that $\eps\le\frac12$. Let $\mathcal B$ be the event that all the degrees of $\RG$ lie between $\frac12d_0$ and $2d_0$ and that $|\lambda_i|>\eps d_0$ for some $i\ge2$. By Proposition~\ref{prop:degrees} it suffices to show that $\U(\mathcal B)\to0$. On $\mathcal B$, let $\lambda=\lambda_i$, and let $x$ and $y$ be orthogonal unit eigenvectors of $A$ for $\lambda_1$ and $\lambda$. Note that $\lambda_1\ge\frac12d_0$, since $\lambda_1$ is at least the mean degree.

\emph{The eigenvectors are spread out.} Let $w\in\{x,y\}$, with the eigenvalue $\lambda_w$. For every round $a$, the Cauchy--Schwarz inequality gives $\lambda_w^2w_a^2=\bigl(\sum_bA_{ab}w_b\bigr)^2\le\deg(a)\sum_bA_{ab}w_b^2$. Hence
\begin{equation}\label{eq:spread}
 \lambda_w^2\max_aw_a^2\le2d_0,\qquad\max_aw_a^2\le\frac2{\eps^2d_0}.
\end{equation}

\emph{A random sample.} Let $q=\frac s{2D}$, with $s$ as in Section~\ref{sec:sample}. Independently of $\Fac$, we put each round in a set $I_*$ with probability $q$, independently for different rounds. With probability $1-o(1)$ this set has at most $s$ elements. We then complete it at random to a set $I$ of $s$ rounds. For a set $I$ of rounds let $A_I$ be the submatrix of $A$ with the rows and the columns in $I$. The set $I$ is independent of $\Fac$, and the rounds are exchangeable under $\U$. So under $\U$ the singular values of $A_I$ have the same law as those of the matrix $A_s$ of Section~\ref{sec:sample}. As $A_{I_*}$ is a submatrix of $A_I$, we have $\sigma_2(A_I)\ge\sigma_2(A_{I_*})$.

\emph{Restriction of the eigenvectors.} We fix $\Fac\in\mathcal B$; the following probabilities and variances concern the choice of $I_*$, and the constants may depend on $\eps$. Let $\xi_a$ be the indicator of $a\in I_*$. For $w,w'\in\{x,y\}$ let
\[
 G_{ww'}=\sum_a\xi_aw_aw_a',\qquad T_{ww'}=\sum_{a,b}A_{ab}\,\xi_a\xi_b\,w_aw_b' .
\]
Let $\delta_{ww'}$ be $1$ if $w=w'$ and $0$ otherwise. Then $\E G_{ww'}=q\delta_{ww'}$ and, by \eqref{eq:spread}, $\Var G_{ww'}\le q\sum_aw_a^2w_a'^2\le Cq/d_0$.

As the diagonal of $A$ vanishes, $\E T_{ww'}=q^2\sum A_{ab}w_aw_b'=q^2\lambda_w\delta_{ww'}$. For the variance we write $T_{ww'}=\sum_{a,b}u_{ab}\xi_a\xi_b$ with the symmetric coefficients $u_{ab}=\frac12A_{ab}(w_aw_b'+w_bw_a')$. Two products $\xi_a\xi_b$ and $\xi_{a_1}\xi_{b_1}$ are independent if they have no common index. If they have exactly one, their covariance is $q^3-q^4$, and if they have two, it is $q^2-q^4$. So
\begin{align}
 \Var T_{ww'}&=4(q^3-q^4)\sum_a\,\sum_{b\ne b_1}u_{ab}u_{ab_1}+2(q^2-q^4)\sum_{a,b}u_{ab}^2\notag\\
 &\le4q^3\sum_a\Bigl(\sum_bu_{ab}\Bigr)^2+2q^2\sum_{a,b}u_{ab}^2\le8q^3d_0+2q^2.\label{eq:varT}
\end{align}
For the last step, $\sum_bu_{ab}=\frac12\bigl(w_a(Aw')_a+w_a'(Aw)_a\bigr)$, and $(Aw)_a^2\le\deg(a)\sum_bw_b^2\le2d_0$, and the same for $w'$; so the first sum is at most $2d_0$. The second sum is at most $\sum_{a,b}\frac12(w_a^2w_b'^2+w_b^2w_a'^2)=1$.

Now $qd_0=\frac{sd_0}{2D}=\frac{d_s}2\to\infty$. So $\Var G_{ww'}=o(q^2)$ and $\Var T_{ww'}=o\bigl((q^2d_0)^2\bigr)$. By Chebyshev's inequality, with probability $1-o(1)$,
\begin{equation}\label{eq:gram}
 G_{ww'}=q(\delta_{ww'}+o(1)),\qquad T_{ww'}=q^2(\lambda_w\delta_{ww'}+o(d_0)),
\end{equation}
for all $w,w'\in\{x,y\}$, uniformly in $\Fac\in\mathcal B$.

\emph{Two large singular values.} Suppose that \eqref{eq:gram} holds. For a unit vector $w$ in the plane spanned by $x$ and $y$, let $w'$ be the unit vector proportional to $Aw$; it is in the same plane. Let $\bar w$ and $\bar w'$ be the restrictions of $w$ and $w'$ to $I_*$. By \eqref{eq:gram} their norms are $(1+o(1))\sqrt q$, and
\[
 \bar w'^\trans A_{I_*}\bar w=q^2\bigl(\norm{Aw}+o(d_0)\bigr)\ge q^2(\eps-o(1))d_0 ,
\]
since $\lambda_1$ and $|\lambda|$ are at least $\eps d_0$. So $\norm{A_{I_*}\bar w}\ge(\eps-o(1))\,qd_0\norm{\bar w}$ for all the vectors $\bar w$, which form a space of dimension $2$. Hence $\sigma_2(A_{I_*})\ge\frac12\eps qd_0=\frac14\eps d_s$.

\emph{Conclusion.} We have shown that $(1-o(1))\,\U(\mathcal B)\le\U\bigl(\sigma_2(A_s)\ge\frac14\eps d_s\bigr)+o(1)$. This event is determined by the first $s$ rounds. By Theorem~\ref{thm:entropy} and Pinsker's inequality its probability under $\U$ differs by $o(1)$ from its probability under $\Qlaw$, which tends to $0$ by Proposition~\ref{prop:sample} and Markov's inequality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:graph}]
Part (i) is Proposition~\ref{prop:degrees}, and the first half of (ii) is Proposition~\ref{prop:spectrum}. For the second half let $0<\eps\le1$, and suppose that all the degrees are in $(1\pm\frac\eps8)d_0$ and that $|\lambda_i|\le\frac\eps8d_0$ for $i\ge2$; this has probability $1-o(1)$. Then $|\lambda_1-d_0|\le\frac\eps8d_0$. Let $w=D^{-1/2}\one$. As the degrees are close to $d_0$, we have $\norm{Aw-d_0w}\le\frac\eps8d_0$. Let $x$ be a unit eigenvector for $\lambda_1$ and $\rho$ the norm of the component of $w$ orthogonal to $x$. On this component $A-d_0$ has all its eigenvalues of modulus at least $(1-\frac\eps8)d_0$, so $\rho\le\frac{\eps/8}{1-\eps/8}\le\frac\eps6$. The norm of $xx^\trans-ww^\trans$ is $\rho$. Since $p_0J=d_0ww^\trans$,
\[
 \norm{A-p_0J}\le\norm{A-\lambda_1xx^\trans}+|\lambda_1-d_0|+d_0\norm{xx^\trans-ww^\trans}\le\Bigl(\frac\eps8+\frac\eps8+\frac\eps6\Bigr)d_0\le\eps d_0.\qedhere
\]
\end{proof}

For the next sections we need Theorem~\ref{thm:graph} in the form of a lower bound for boundaries. For a graph $H$ on a set $V$ and for $S,T\subset V$, let $\bd_H(S,T)$ be the number of ordered pairs $(x,y)$ of adjacent vertices of $H$ for which exactly one of the statements $x\in S$ and $y\in T$ is true. The sets $S$ and $T$ are arbitrary; they may intersect. The number of ordered pairs of adjacent vertices with $x\in S$ and $y\in T$ is denoted by $e_H(S,T)$, so that
\begin{equation}\label{eq:bd}
 \bd_H(S,T)=\sum_{x\in S}\deg x+\sum_{y\in T}\deg y-2e_H(S,T).
\end{equation}

\begin{corollary}\label{cor:boundary}
For every $\eps>0$, with probability $1-o(1)$ under $\U$ all the degrees of $\RG$ are in $(1\pm\eps)d_0$, and
\[
 \bd_\RG(S,T)\ge\bigl(\tfrac12-\eps\bigr)d_0(|S|+|T|)\qquad\text{for all }S,T\subset\{1,\dots,D\}\text{ with }|S|+|T|\le D .
\]
\end{corollary}
\begin{proof}
We apply Theorem~\ref{thm:graph} with $\eps/2$. By part (ii)
\[
 2e_\RG(S,T)\le2p_0|S||T|+\eps d_0\sqrt{|S||T|}\le d_0\frac{(|S|+|T|)^2}{2D}+\frac\eps2d_0(|S|+|T|)\le\frac{1+\eps}2d_0(|S|+|T|),
\]
and the first two terms of \eqref{eq:bd} are together at least $(1-\frac\eps2)d_0(|S|+|T|)$.
\end{proof}

\section{Hamilton cycles in graphs with large boundaries}\label{sec:cycles}

This section is deterministic. It does not mention one-factorizations.

\begin{proposition}\label{prop:cycles}
For every $\eps\in(0,1)$ there are $\eta>0$ and $m_0$ such that the following holds. Let $H$ be a graph with $m\ge m_0$ vertices and let $d\ge m^{2/5}$ be a real number such that
\begin{enumerate}
\item[(i)] $|\deg x-d|\le\eta d$ for every vertex $x$;
\item[(ii)] $\bd_H(S,T)\ge\frac13d(|S|+|T|)$ for all sets $S,T$ of vertices with $|S|+|T|\le m$.
\end{enumerate}
Then $H$ has at least $\bigl((1-\eps)\frac d\e\bigr)^m$ directed Hamilton cycles.
\end{proposition}

Here a \emph{directed Hamilton cycle} of $H$ is a cyclic permutation $\sigma$ of the vertices, with a single cycle, such that $x$ and $\sigma x$ are adjacent for all $x$. For $m\ge3$ each Hamilton cycle gives two of them. We denote their number by $\operatorname{cyc}(H)$.

A sparse random subgraph was already used in this way, for the same purpose, in \cite[Lemma~3.4]{Euler}, under more precise hypotheses on the degrees. The next lemma is \cite[Lemma~3.2]{Euler}, a form of Cheeger's inequality. We repeat its proof.

\begin{lemma}\label{lem:cheeger}
Let $W$ be a doubly stochastic matrix with rows and columns indexed by a set $V$ of $m$ elements. For $S,T\subset V$ let $\bd_W(S,T)$ be the sum of the entries $W_{xy}$ for which exactly one of the statements $x\in S$ and $y\in T$ is true. If $\bd_W(S,T)\ge\kappa_0(|S|+|T|)$ whenever $|S|+|T|\le m$, where $\kappa_0>0$, then $1-\sigma_2(W)\ge\frac12\kappa_0^2$.
\end{lemma}
\begin{proof}
Let $f,g\ge0$ be functions on $V$ which are positive at no more than $m$ places in all. We integrate the hypothesis for the sets $\{f^2>\tau\}$ and $\{g^2>\tau\}$ over $\tau>0$ and use the Cauchy--Schwarz inequality:
\[
 \kappa_0\Bigl(\sum_xf_x^2+\sum_yg_y^2\Bigr)\le\sum_{x,y}W_{xy}|f_x^2-g_y^2|\le\Bigl(\sum_{x,y}W_{xy}(f_x-g_y)^2\Bigr)^{1/2}\Bigl(\sum_{x,y}W_{xy}(f_x+g_y)^2\Bigr)^{1/2}.
\]
The last factor is at most $(2\sum f_x^2+2\sum g_y^2)^{1/2}$. So $\sum W_{xy}(f_x-g_y)^2\ge\frac{\kappa_0^2}2(\sum f_x^2+\sum g_y^2)$.

Now let $f,g$ be arbitrary, and let $\omega$ be a median of the $2m$ numbers $f_x,g_y$. The positive parts of $f-\omega$ and $g-\omega$ satisfy the above condition on the number of places, and so do the negative parts. For real numbers $z^+$ denotes the positive part and $z^-$ the negative part; then $(z-z_1)^2\ge(z^+-z_1^+)^2+(z^--z_1^-)^2$. Hence
\[
 \sum_{x,y}W_{xy}(f_x-g_y)^2\ge\frac{\kappa_0^2}2\Bigl(\sum_x(f_x-\omega)^2+\sum_y(g_y-\omega)^2\Bigr).
\]
The vector $\one$ is a left and right singular vector of $W$ for the singular value $1$, which is the largest one. So there are unit vectors $f,g$ orthogonal to $\one$ with $f^\trans Wg=\sigma_2(W)$. For them the left side is $2-2\sigma_2(W)$, and each of the two sums on the right is at least $1$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:cycles}]
We choose $\eta\le\frac1{24}$ so small that $(1+12\eta)^{-1}\ge1-\frac\eps2$. In the proof $m$ is large in terms of $\eta$. Put
\[
 r=\lceil\log m\rceil,\qquad\Delta=r^3,\qquad\theta=\frac\Delta d<1 .
\]
Let $H'$ be the random graph obtained from $H$ by keeping each edge with probability $\theta$, independently. Let $A'$ be its adjacency matrix.

\emph{Step 1: a typical sparse subgraph.} With probability at least $\frac12$ the graph $H'$ has the following three properties.
\begin{enumerate}
\item[(a)] $|\deg_{H'}x-\Delta|\le2\eta\Delta$ for every vertex $x$.
\item[(b)] $\bd_{H'}(S,T)\ge\frac16\Delta(|S|+|T|)$ if $|S|+|T|\le m$.
\item[(c)] Every set of $k$ vertices, $1\le k\le2m^{1/500}$, contains fewer than $3k$ edges of $H'$.
\end{enumerate}
For (a), the mean of $\deg_{H'}x$ is in $(1\pm\eta)\Delta$, and by Chernoff's inequality a given vertex fails with probability at most $2\exp(-c'\eta^2r^3)$, which is much smaller than $\frac1m$. For (b), let $k=|S|+|T|\ge1$. The number $\bd_{H'}(S,T)$ is a sum of independent variables, one for each edge of $H$, with values in $\{0,1,2\}$, and by (ii) its mean is at least $\frac13\Delta k$. It is less than half of its mean with probability at most $\exp(-c'\Delta k)$. There are at most $(2m)^k$ pairs $(S,T)$ with $|S|+|T|=k$, and $\Delta=r^3$ is much larger than $\log m$, so the sum of all these probabilities tends to $0$. For (c), the probability that some set of $k$ vertices contains $3k$ edges is at most
\[
 m^k(k^2)^{3k}\theta^{3k}=(m\,k^6\,\theta^3)^k,\qquad m\,k^6\,\theta^3\le64\,m^{1+6/500}\,\frac{r^9}{m^{6/5}}\to0,
\]
and the sum over $k$ tends to $0$.

In Steps 2 and 3 we fix a graph $H'$ with these properties.

\emph{Step 2: doubly stochastic weights.} Let $\kappa=12\eta\le\frac12$. We claim that there is a doubly stochastic matrix $W$ with
\begin{equation}\label{eq:W}
 \frac{1-\kappa}\Delta A'\le W\le\frac{1+\kappa}\Delta A'\qquad\text{(entry by entry)}.
\end{equation}
We look for $W$ in the form $\frac{1-\kappa}\Delta A'+Y$. Then $Y$ must satisfy $0\le Y\le\frac{2\kappa}\Delta A'$, and its sums over the row $x$ and over the column $x$ must both be equal to $1-\frac{1-\kappa}\Delta\deg_{H'}x$. These numbers are nonnegative, since $(1-12\eta)(1+2\eta)\le1$. By the max-flow min-cut theorem such a $Y$ exists if for all $S,T\subset V$
\[
 \sum_{x\in S}\Bigl(1-\frac{1-\kappa}\Delta\deg_{H'}x\Bigr)-\sum_{y\in T}\Bigl(1-\frac{1-\kappa}\Delta\deg_{H'}y\Bigr)\le\frac{2\kappa}\Delta E_1,
\]
where $E_1=e_{H'}(S,V\setminus T)$. Let $E_2=e_{H'}(V\setminus S,T)$. Then $\sum_{x\in S}\deg_{H'}x-\sum_{y\in T}\deg_{H'}y=E_1-E_2$ and $E_1+E_2=\bd_{H'}(S,T)$, so the condition can be written as
\begin{equation}\label{eq:cut}
 \Delta(|S|-|T|)\le(E_1-E_2)+\kappa(E_1+E_2).
\end{equation}
Suppose first that $|S|+|T|\le m$. By (a) we have $E_1-E_2\ge\Delta(|S|-|T|)-2\eta\Delta(|S|+|T|)$, and by (b) $\kappa(E_1+E_2)\ge12\eta\cdot\frac16\Delta(|S|+|T|)$. So \eqref{eq:cut} holds. Suppose now that $|S|+|T|>m$. Let $S^c$ and $T^c$ be the complements. The matrix $A'$ is symmetric, so $E_1=e_{H'}(T^c,S)$ and $E_2=e_{H'}(T,S^c)$. Therefore \eqref{eq:cut} for the pair $(S,T)$ is the same condition as for the pair $(T^c,S^c)$, because $|T^c|-|S^c|=|S|-|T|$, and $|T^c|+|S^c|<m$. This proves the claim.

\emph{Step 3: $W$ is admissible at the scale $r$}, with $a=\frac12$, $\varrho_1=1$, $\varrho_2=4$, and a function $\nloc$ which does not depend on anything: let $\nloc(C)$ be such that $r^C\le\e^{(r-1)/500}$ for all $r\ge\nloc(C)$.
\begin{itemize}
\item (H1): the diagonal of $A'$ vanishes, and $\log m\le r\le r^4$.
\item (H2): by \eqref{eq:W} and (b), $\bd_W(S,T)\ge\frac1{2\Delta}\bd_{H'}(S,T)\ge\frac1{12}(|S|+|T|)$ if $|S|+|T|\le m$. By Lemma~\ref{lem:cheeger} we have $1-\sigma_2(W)\ge\frac1{288}\ge\frac1r$.
\item (H3): the nonzero entries are at least $\frac{1-\kappa}\Delta\ge\frac1{2r^3}\ge r^{-4}$.
\item (H4): let $\nloc(C)\le r$ and $|S|,|T|\le r^C$. Since $\e^{r-1}<m$, we have $r^C\le m^{1/500}$. So the set $U=S\cup T$ has at most $2m^{1/500}$ elements. By (c), every nonempty subset $U'$ of $U$ contains a vertex which has at most $5$ neighbours in $U'$. We remove such vertices one after the other and direct each edge of $H'$ inside $U$ away from the end which is removed first. So the matrix $A'_{U,U}$ is $A_1+A_1^\trans$, where $A_1$ has entries $0$ and $1$, row sums at most $5$ and column sums at most $2\Delta$. The square of the norm of a nonnegative matrix is at most the product of the largest row sum and the largest column sum. So $\norm{A'_{U,U}}\le2\sqrt{10\Delta}$ and
\[
 \norm{W_{S,T}}\le\frac2\Delta\norm{A'_{U,U}}\le\frac{4\sqrt{10}}{\sqrt\Delta}=\frac{4\sqrt{10}}{r^{3/2}}\le r^{-1/2}.
\]
\end{itemize}

\emph{Step 4: counting.} The numbers $a,\varrho_1,\varrho_2$ and the function $\nloc$ are fixed once and for all, so Theorem~\ref{thm:real} applies to all the matrices $W$ of Step 3, with the same sequence $\eps_r\to0$, if $m$ is large enough. By \eqref{eq:W} the entries of $W$ are at most $\frac{1+\kappa}\Delta$, and their sum is $m$, so $-\sum W_{xy}\log W_{xy}\ge m\log\frac\Delta{1+\kappa}$. Hence, with probability at least $\frac12$,
\[
 \operatorname{cyc}(H')\ge\Bigl(\frac\Delta{(1+\kappa)\e}\Bigr)^m\e^{-\eps_rm}.
\]
On the other hand a directed Hamilton cycle of $H$ uses $m$ different edges, so it survives in $H'$ with probability $\theta^m$, and $\E\operatorname{cyc}(H')=\theta^m\operatorname{cyc}(H)$. As $\Delta/\theta=d$,
\[
 \operatorname{cyc}(H)\ge\frac12\,\theta^{-m}\Bigl(\frac\Delta{(1+\kappa)\e}\Bigr)^m\e^{-\eps_rm}=\frac12\Bigl(\frac d{(1+\kappa)\e}\Bigr)^m\e^{-\eps_rm},
\]
and this is at least $\bigl((1-\eps)\frac d\e\bigr)^m$ if $m$ is large, by the choice of $\eta$.
\end{proof}

Note that the sparse graph loses nothing in the count to this order. A Hamilton cycle of $H$ is destroyed with probability close to $1$, but the expected number of those which survive is known exactly.

\section{Proof of Theorems~\ref{thm:circle} and~\ref{thm:count}}\label{sec:proofs}

Let $\eps\in(0,1)$, and let $\eta$ be as in Proposition~\ref{prop:cycles}. We may assume that $\eta\le\frac\eps6$. We assume that $\RG$ satisfies the conclusion of Corollary~\ref{cor:boundary} with $\min(\frac\eta2,\frac1{12})$ in place of $\eps$. This has probability $1-o(1)$. We show that the conclusions of the theorems follow from it, if $N$ is large in terms of $\eps$. Recall that $d_0\sim c\sqrt N$, so $d_0\ge D^{2/5}$.

\begin{proof}[Proof of Theorem~\textup{\ref{thm:circle}(i)} and lower bound in Theorem~\textup{\ref{thm:count}}]
The graph $H=\RG$, with $m=D$ and $d=d_0$, satisfies (i) and (ii) of Proposition~\ref{prop:cycles}. A circular order of the rounds, up to rotation and reflection, is a Hamilton cycle of $\RG$, and it corresponds to two directed Hamilton cycles. So
\begin{equation}\label{eq:low}
 2h(\Fac)=\operatorname{cyc}(\RG)\ge\Bigl((1-\eps)\frac{d_0}\e\Bigr)^D,
\end{equation}
and in particular $h(\Fac)\ge1$.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:circle}(ii)}]
Let $i$ be any round, and let $H=\RG-i$ be the graph on the $D-1$ other rounds. The degrees decrease by at most $1$. If $S$ and $T$ are sets of rounds different from $i$ with $|S|+|T|\le D-1$, then
\[
 \bd_H(S,T)\ge\bd_\RG(S,T)-|S|-|T| ,
\]
since the pairs which are lost are the pairs $(x,i)$ with $x\in S$ and the pairs $(i,y)$ with $y\in T$. As $d_0\to\infty$, the graph $H$ still satisfies (i) and (ii) of Proposition~\ref{prop:cycles}, with $m=D-1$ and $d=d_0$. This is true for all $i$ at the same time, because the proposition is deterministic. So $H$ has a Hamilton cycle. Its length $D-1=N-2$ is even. We take every second edge of this cycle, and obtain a grouping of the $D-1$ rounds in pairs which are edges of $\RG$. Each pair is a Hamilton cycle of $K_N$. These cycles have no common edge, and together they contain all the edges of $K_N$ except those of $M_i$.
\end{proof}

\begin{proof}[Upper bound in Theorem~\textup{\ref{thm:count}}, and conclusion]
The number $\operatorname{cyc}(\RG)$ is at most the permanent of $A$, the number of permutations $\sigma$ such that $i$ and $\sigma i$ are adjacent for all $i$. By Br\`egman's inequality \cite{Br} and Stirling's formula in the form $(k!)^{1/k}\le\frac k\e(1+O(\frac{\log k}k))$,
\[
 2h(\Fac)\le\per A\le\prod_{i=1}^D\bigl((\deg i)!\bigr)^{1/\deg i}\le\Bigl((1+\eps)\frac{d_0}\e\Bigr)^D ,
\]
for $N$ large, because all the degrees are at most $(1+\frac\eta2)d_0\le(1+\frac\eps{12})d_0$. With \eqref{eq:low} we see that for every fixed $\eps\in(0,1)$
\[
 \bigl|\log h(\Fac)-D(\log d_0-1)\bigr|\le D\log\frac1{1-\eps}+1
\]
with probability $1-o(1)$. So this is still true if $\eps$ is replaced by a sequence which tends to $0$ sufficiently slowly, and the right side is then $o(N)$. This is the first statement of Theorem~\ref{thm:count}. The second one follows, since $\log d_0=\log c+\frac12\log N+O(\frac1N)$ and $D=N-1$.
\end{proof}

\begin{remark}\label{rem:groupings}
The same argument counts the groupings of Theorem~\ref{thm:circle}(ii). Let $g_i(\Fac)$ be the number of ways to group the rounds other than $i$ in Hamiltonian pairs. With probability $1-o(1)$ one has $\log g_i(\Fac)=\frac D2(\log d_0-1)+o(D)$, uniformly in $i$. Indeed $g_i(\Fac)^2$ is the number of ordered pairs of perfect matchings of $\RG-i$. Each Hamilton cycle of $\RG-i$ gives two such ordered pairs, and is determined by each of them, so $g_i(\Fac)^2\ge\operatorname{cyc}(\RG-i)$. On the other hand, the union of two perfect matchings consists of common edges and even cycles. We make it a permutation of the rounds by directing each cycle, from its smallest element, along the first matching. This is an injective map, so $g_i(\Fac)^2$ is at most the permanent of the adjacency matrix of $\RG-i$. We conclude as above.
\end{remark}

\section{Numerical data}\label{sec:numerics}

The programs accompany the source files of this paper, in the folder \texttt{program}. They are not part of the proofs.

\subsection{Exact enumeration}
For $N=6$ there are $6$ one-factorizations, if the order of the rounds is forgotten. In all of them every pair of rounds is Hamiltonian. For $N=8$ our enumeration gives $6240$, which agrees with the known number \cite{OEIS}. Table~\ref{tab:eight} classifies them according to the graph $\RG$.

\begin{table}[ht]
\centering
\begin{tabular}{r l r l}
\toprule
number & degrees in $\RG$ & circular orders & groupings, for each omitted round\\
\midrule
$30$ & $0,0,0,0,0,0,0$ & $0$ & none\\
$630$ & $0,2,2,2,2,4,4$ & $0$ & none\\
$420$ & $3,3,3,3,4,4,4$ & $0$ & $6$ for four of the rounds, none for the three others\\
$2520$ & $2,4,4,4,4,5,5$ & $8$ & between $2$ and $8$\\
$1680$ & $5,5,5,5,5,5,6$ & $120$ & $8$ or $10$\\
$960$ & $6,6,6,6,6,6,6$ & $360$ & $15$\\
\bottomrule
\end{tabular}
\medskip
\caption{The $6240$ one-factorizations of $K_8$. The last column gives the numbers of groupings of the six other rounds in Hamiltonian pairs.}\label{tab:eight}
\end{table}

So $5160$ one-factorizations of $K_8$ are sequentially perfect and $1080$ are not. In the first line all unions are pairs of four-cycles, as in the example $N=2^k$ of Section~\ref{ss:example}. In the third line $\RG$ is the complete bipartite graph $K_{3,4}$, which has no Hamilton cycle although its degrees are at least $3$. The example of Section~\ref{ss:example} with $8$ circular orders belongs to the fourth line. For $N=8$ the two conclusions of Theorem~\ref{thm:circle} hold for the same one-factorizations.

\subsection{The operator $R$ and Lemma~\ref{lem:ratio}}
For $N=4,6,8,10$ we computed the spectrum of the operator $R$ of Section~\ref{sec:kernel} numerically, from its exact matrix. In all four cases $-1/(N-2)$ is an eigenvalue, up to rounding errors, with multiplicity $2,9,20,35$, that is, $N(N-3)/2$, and it has the largest modulus after the eigenvalue $1$. For $N=6$ the eigenvalue $+\frac14$, with multiplicity $5$, has the same modulus; in the other cases there is no other eigenvalue of this modulus.

For $N\in\{12,16,20,24\}$ and $t\le3$ we computed the quotient in Lemma~\ref{lem:ratio} exactly for four random graphs $F$ in each case. For the graphs $F$ which we drew, the relative error is at most $0.82\,\frac{t+1}{N^2}$. We do not claim that this constant is valid for all $F$.

\subsection{Simulation}
For larger $N$ we used the program of \cite[Section~12]{RS}: the sequential construction, followed by a Markov chain which preserves the uniform law on one-factorizations. We have no bound for its mixing time, and we do not know whether it is irreducible, so the samples are only approximately uniform. Table~\ref{tab:sim} gives the results.

\begin{table}[ht]
\centering
\begin{tabular}{r r c c c c r r}
\toprule
 & & \multicolumn{3}{c}{degrees, divided by $d_0$} & & & \\
\cmidrule(lr){3-5}
$N$ & samples & mean & smallest & largest & $\max_{i\ge2}|\lambda_i|/d_0$ & circle & groupings\\
\midrule
$10$ & $2000$ & $0.969$ & $0.64$ & $1.25$ & $0.433$ & $1967$ & $1967$\\
$12$ & $2000$ & $0.963$ & $0.61$ & $1.30$ & $0.454$ & $1975$ & $1976$\\
$16$ & $1000$ & $0.980$ & $0.58$ & $1.37$ & $0.461$ & $993$ & $993$\\
$20$ & $1000$ & $0.984$ & $0.55$ & $1.41$ & $0.461$ & $996$ & $996$\\
$30$ & $500$ & $0.987$ & $0.53$ & $1.47$ & $0.452$ & $500$ & $500$\\
$46$ & $200$ & $0.991$ & $0.52$ & $1.49$ & $0.436$ & $200$ & $200$\\
$64$ & $100$ & $0.996$ & $0.52$ & $1.51$ & $0.414$ & $100$ & $100$\\
$100$ & $30$ & $0.996$ & $0.53$ & $1.53$ & $0.388$ & $30$ & $30$\\
\bottomrule
\end{tabular}
\medskip
\caption{Simulated one-factorizations. Columns 3 to 6 are averages over the samples of the mean degree, the smallest degree, the largest degree and the second largest eigenvalue in modulus. The column ``circle'' gives the number of samples for which a circular order of all the rounds was found, and the column ``groupings'' the number of samples for which the rounds other than $i$ can be grouped in Hamiltonian pairs for every $i$.}\label{tab:sim}
\end{table}

For $N\ge16$ a circular order was looked for by a heuristic method: an order which is found is a proof, but a failure is not. For $N\le12$ the search is exhaustive. In all the $830$ samples with $N\ge30$ a circular order was found. For $16\le N\le20$ the $11$ failures are exactly as many as the samples with a round of degree at most $1$, for which there is no circular order.

The convergence in Theorem~\ref{thm:graph} is slow. In a random graph with $D$ vertices and mean degree $d_0$ one finds deviations of the degrees of order $\sqrt{d_0\log D}$, and nontrivial eigenvalues of modulus about $2\sqrt{d_0}$. For $N=100$ one has $d_0\approx20.5$ and $2/\sqrt{d_0}\approx0.44$. The data suggest a similar behaviour for $\RG$, but we prove only that these quantities are $o(d_0)$.

\section{Remarks}\label{sec:remarks}

\emph{Rates.} Our proof gives no bound for the probabilities of the exceptional events, because no rate is known in Theorem~\ref{thm:entropy}. The probability that $\Fac$ has no circular order is at least the probability that some round is in no Hamiltonian pair. If the degrees behaved like Poisson variables of mean $d_0$, this would have probability about $N\e^{-d_0}$; this is only a heuristic.

\emph{Existence of the circle alone.} For the existence in Theorem~\ref{thm:circle}, without the count, one can also combine Theorem~\ref{thm:graph} with a theorem of Dragani\'c, Montgomery, Munh\'a Correia, Pokrovskiy and Sudakov \cite[Theorem~1.4]{DMMPS}: a graph is Hamiltonian if, for a large constant $C$, every set of fewer than $m/2C$ of its $m$ vertices has at least $C$ times as many neighbours outside, and any two disjoint sets of at least $m/2C$ vertices are joined by an edge. For small $\eps$ these properties follow from the bound for $\norm{A-p_0J}$ and from the bounds for the degrees. We used Theorem~\ref{thm:real} because it gives the number of cycles as well.

\emph{Questions.} (1) How many circular orders can be chosen such that no pair of rounds is consecutive in two of them? Each order uses two edges of $\RG$ at every round, so there are at most $(\frac12+o(1))d_0$. Is this the right number with high probability?

(2) Is $\max_{i\ge2}|\lambda_i|=(2+o(1))\sqrt{d_0}$ with high probability, as for a random graph?

(3) Is there an asymptotic formula for the mean of $h(\Fac)$, with a relative error $o(1)$? Theorem~\ref{thm:count} determines only the logarithm of $h(\Fac)$, up to an error $o(N)$.

\section*{Declaration}

\emph{Use of AI tools.} This work relies heavily on AI systems. The question, the statements of the three theorems and a first proposed proof, which had not been reviewed, come from unpublished notes written by Astra~6.3. The proof given here is by Claude Opus~5.6 (Anthropic), used through Claude Code. It follows these notes closely in two places: Lemma~\ref{lem:one}, and Proposition~\ref{prop:degrees}, including the use of \eqref{eq:transfer} for blocks of rounds. Two ideas of the notes are also used here, with different proofs: to bound the spectrum of $\RG$ by counting circles of Hamiltonian pairs, and to bound the eigenvalues of the operator $R$ by their multiplicities, which are large because of the action of the symmetric group. The idea of applying a theorem on the realization of matrices to a sparse part of the graph $\RG$ is also in the notes, and so is the count of Remark~\ref{rem:groupings}. The other parts are due to Claude Opus~5.6: Section~\ref{sec:matchings}, the proofs of Lemma~\ref{lem:kernel} and Proposition~\ref{prop:circle}, the use of a sample of the rounds in Section~\ref{sec:sample} and the passage from the sample to the whole graph in Section~\ref{sec:spectrum}, which replace an estimate of the notes for the uniform law that we have not verified, and the proof of Proposition~\ref{prop:cycles}. Claude Opus~5.6 also simplified the proof, wrote the text, wrote and ran the programs, and searched the literature.\leandeclaration

The proof and the whole text have been reread critically by separate AI agents. These rereadings are not a substitute for peer review: no human expert has checked the paper. The author directed the work.

\bibliographystyle{alphaurl}
\bibliography{references}

\end{document}